\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{newpxtext}
\usepackage[english]{babel}
\usepackage[margin=27mm,headheight=15pt,headsep=16pt,footskip=29pt]{geometry}
\usepackage{amsmath,amsthm,mathtools,newpxmath,microtype,enumitem,booktabs,array,tikz-cd}
\usepackage{xcolor}
\usepackage{fancyhdr,xurl}
\usepackage[colorlinks=true,allcolors=teal!70!black,bookmarksnumbered]{hyperref}
\hypersetup{pdftitle={Integral points over orders in all number fields},pdfauthor={Taoyu Zhu}}
\usepackage[font=small,labelfont=bf]{caption}
\definecolor{ink}{HTML}{164E54}
\setlist[enumerate]{label=\textup{(\roman*)},leftmargin=2em,topsep=4pt,itemsep=2pt}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\newenvironment{restated}[1]{\par\medskip\noindent\textbf{Theorem~\ref{#1}.}\enspace\itshape}{\par\medskip}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\F}{\mathbb F}

\allowdisplaybreaks[2]
\title{\bfseries Integral points over orders in all number fields}
\author{Taoyu Zhu$^{1,2}$\\[4pt]
\small $^{1}$ Biomedical Pioneering Innovation Center (BIOPIC), Peking University\\
\small $^{2}$ Ourproof}
\date{Research draft, 26 December 2026}

\begin{document}
\maketitle
\begin{abstract}
We construct a computable Galois-invariant subring of the
algebraic integers which meets every number field in an
order and has undecidable solubility for smooth plane cubics.
The primes dividing the indices of these orders can grow
faster than any prescribed computable bound.
At each new output of a program we adjoin two quadratic
generators and use congruences at two primes to exclude new
points on the other cubics.
An independent enlargement of the orders puts every algebraic
integer into the ring up to an integer multiple while excluding
new points of small height.
On the totally real part this gives smooth quartics in three or
more variables with finite sets of solutions per output and
simultaneous local points.
\end{abstract}
\section*{AI Disclosure}
The author proposed studying few-variable equations and their
extensions and supplied earlier manuscripts. OpenAI's Codex
agents developed the mathematical arguments, wrote the text
and ran finite checks. The deductions here have not undergone
external peer review or formal verification.
{\small\tableofcontents}
\clearpage
\section{Introduction}
The theorem of Davis, Putnam, Robinson and Matiyasevich
\cite{DPR,Mat} represents computably enumerable sets by
Diophantine equations. The number of variables matters when
the ring is fixed. Sun and Xie~\cite[Theorem~1.1]{SX} give
representations with five ordinary integers, and with three
ordinary integers and one nonnegative integer.
The three- and four-variable problems over \(\Z\) remain
open here.

Changing the ground ring permits different constructions.
Shlapentokh~\cite{Sh103} studied undecidability in algebraic
extensions of totally real fields. Ganz~\cite[Theorem~5.2(3)]{Ganz103}
constructs a computable algebraic field with decidable root
set and a complete existence problem for systems of quadratics
in three variables. We ask how much of the algebraic closure
can be retained as a fraction field while the ring still
admits representations by a single low-degree equation.
We impose the additional condition that the ring meet
each finite subfield in a full lattice.

\begin{definition}\label{def:ell122}
Let \(W_j(e)\) be the set of distinct natural numbers printed
by program \(j\) on input \(e\), with \(0\in\mathbb N\).
A partition by outputs is a disjoint union of the entire
solution set into one nonempty finite set per member of
\(W_j(e)\). We ask that given an actual output its set
can be listed whenever the domain has decidable membership.
Fix a computable algebraic closure of \(\Q\).
For a number field \(E\), a finite set \(S\) of its finite
places and an algebraic extension \(K/E\), write
\(\mathcal O_{K,S}\) for the elements integral away from
the places over \(S\). Effective Northcott means that all
elements of absolute multiplicative height up to a given
rational bound can be listed.
\end{definition}

For \(m>1\), a prime \(p\) and \(0<r<p\), put
\begin{equation}\label{eq:basic122}
 \Phi_m(X,Y)=XY(X-Y)+Y-mX,\qquad Y=r+pV .
\end{equation}
We count total degree in the unknowns only.

Write \(\mathcal I\) for all algebraic integers and
\(\mathcal T\) for the totally real ones. The field of totally
real algebraic numbers is denoted by \(\Q^{\rm tr}\). For a
finite set \(S\) of rational primes, \(A[S^{-1}]\) inverts
those primes in \(A\).

\begin{restated}{th:orders139}
There is a decidable Galois-invariant unital subring
\(R\subset\mathcal I\). Put \(R^+=R\cap\mathcal T\).
It has the following properties.
\begin{enumerate}
\item For every number field \(K\), \(R\cap K\) is a
computable order in \(K\). The fraction fields of \(R\)
and \(R^+\) are \(\overline{\Q}\) and \(\Q^{\rm tr}\).
Every \(R[S^{-1}]\) has decidable membership and effective
Northcott, uniformly in the finite set \(S\).
\item The primes dividing at least one index
\([\mathcal O_K:R\cap K]\) form a recursive sequence
\(p_1^*<p_2^*<\cdots\). Given any computable function
\(f\) one can carry out the construction with
\(p_i^*>f(i)\) for every \(i\). The same sequence is
obtained by considering only totally real \(K\).
\item Given \(S\), a program \(j\) and input \(e\), one
can compute three positive integers \(m,p,r\), with
\(m>4,\ p>7\) prime and \(0<r<p\), such that the cubic
\[
             \Phi_m(X,r+pV)=0,\qquad
             \Phi_m(X,Y)=XY(X-Y)+Y-mX
\]
has a partition by the distinct outputs of \(W_j(e)\)
over every ring
\[
                   R^+\subseteq A\subseteq R[S^{-1}].
\]
In the largest ring each group is finite and effectively
listable given the output. Each contains an orbit of four
points in \((R^+)^2\) with the two coordinates generating
distinct real quadratic fields. The lists over \(A\) are
effective when membership in \(A\) is decidable.
\item In each arity \(n\ge3\) the same parameters give a
smooth geometrically integral affine quartic with the
partition property over every common ring
\[
                R^+\subseteq A\subseteq
                         R[S^{-1}]\cap\mathcal T .
\]
The quartics have infinitely many rational points integral
and smooth modulo any prescribed finite set of primes
simultaneously. The cubic has smooth projective closure
and smooth integral points locally at every prime.
\end{enumerate}
\end{restated}

In particular one can first fix the same ring \(R^+\)
for all inputs. Even adjoining finitely many totally real
algebraic integers preserves the reduction. The construction
uses a computable coefficient rule. No polynomial dependence
on the program index is assumed. The theorem concerns the
union of the orders. It gives no undecidability assertion
for any one order in a finite extension of \(\Q\).

The geometric input is Levin's result on quadratic integral
points~\cite[Theorem~4.3(b)]{Levin109}. It leaves finitely
many exceptional extensions without requiring us to know
their list. We test the proposed extensions individually
using the effective bounds of B\'erczes, Evertse and
Gy\H{o}ry~\cite[Theorem~2.2]{BEG}. The final section shows
that the degree thresholds are sharp under the stated
finiteness promises.

\section{The cubic and its projections}
\subsection{Three projections of the cubic}

Set \(s=X-Y\). Solving \(\Phi_m=0\) with one of \(X,Y,s\)
fixed gives three quadratic equations with discriminants
\begin{equation}\label{eq:disc122}
\begin{aligned}
 D_X(X)&=(X^2+1)^2-4mX^2,\\
 D_Y(Y)&=(Y^2+m)^2-4Y^2,\\
 D_s(s)&=(s^2+1+m)^2-4m .
\end{aligned}
\end{equation}
For the third equation substitute \(X=Y+s\) to obtain
\(sY^2+(s^2+1-m)Y-ms=0\). In each projection a zero
leading coefficient gives just the origin. The first
discriminant is separable since \(m\ne0,1\). On \(X\ne0\)
the curve is isomorphic to the corresponding open of
\(Z^2=D_X(X)\) by \(Z=2XY-X^2-1\). At the origin
\(\Phi_Y=1\). The points at infinity are the three
distinct simple intersections in the directions of the
axes and the diagonal. Thus the projective cubic is smooth,
hence geometrically integral of genus one.

\begin{lemma}\label{lem:directions122}
Fix a number field \(J\) and finitely many allowed denominator
places. The integral points away from these places on
\(\Phi_m=0\) over \(J\) are effectively listable.
For all but finitely many quadratic extensions \(J'/J\),
every new such point over \(J'\) has at least one of
\(X,Y,X-Y\) in \(J\). Moreover, suppose an odd rational
prime \(q\) splits completely in \(J\), both \(m,1-m\)
are nonsquares modulo \(q\), and no denominators over
\(q\) are allowed. If \(J'/J\) ramifies above \(q\),
there is no new point of any of those three kinds.
\end{lemma}
\begin{proof}
Use the effective hyperelliptic bound of B\'erczes, Evertse
and Gy\H{o}ry~\cite[Theorem 2.2]{BEG} on \(Z^2=D_X(X)\),
recover \(Y\) and test integrality. Check the origin separately.

After a fixed finite enlargement of the places, affine
integral points are integral relative to the three points
at infinity. Indeed the projective model with this divisor
and the affine identification extend away from finitely
many primes. Levin~\cite[Theorem 4.3(b)]{Levin109},
with three rational boundary points and degree two,
puts all but finitely many new conjugate pairs in fibres
of degree-two maps to the line taking the boundary into
two values. The two conjugates are distinct, so a map
of degree one could not occur. Two boundary points must
form a fibre. If the third is \(A\), the conjugate pair
plus \(A\) is linearly equivalent to a line section.
The plane coordinates give the full space of sections by
Riemann--Roch. Hence the line joining the conjugates passes
through \(A\). The three possible directions give precisely
the three projections in the statement. Each exceptional
new point determines its own quadratic extension.

At the stated prime neither \(D_X\) nor \(D_s\) can vanish
in the residue field since \(m\) is a nonsquare. For \(D_X\)
use also \(D_X(0)=1\). The factors of \(D_Y\) are
\((Y\pm1)^2-(1-m)\), so \(D_Y\) cannot vanish either.
If a projected coordinate is old and integral at a ramified
place, the quadratic extension generated by the point would
be obtained by adjoining a square root of a unit there.
This is impossible at an odd ramified place.
\end{proof}

\subsection{A congruence at a split prime}

For an integer \(m>1\) define
\[
        d(h)=h^2-4,\qquad B_m(h)=(h^2-2)^2-4m.
\]
Write \(M_m\) for the splitting field over \(\Q\) of \(B_m\)
with the square roots of \(d(\alpha)\) for all four roots
\(\alpha\) adjoined. It is Galois and unramified outside
\(2m(m-1)\). Indeed one adjoins \(\sqrt m\), then the
square roots of \(2\pm2\sqrt m\) and \(-2\pm2\sqrt m\).
The two products within each pair equal \(4(1-m)\).
In particular \(B_m\) is separable.

\begin{lemma}\label{lem:mark122}
Suppose \(J\) is a number field with \(\sqrt m\notin J\),
and fix finitely many denominator places. We can find an
arbitrarily large prime \(p\) and \(0<r<p\) such that
\(\Phi_m(X,r+pV)=0\) has no solution in the given ring
of integers with denominators.
The cubic has smooth real points and smooth integral
points locally at every prime.
One can further prescribe \(h\bmod p^2\) ensuring
\begin{equation}\label{eq:p122}
   d(h)\not\equiv0\bmod p,\quad
   p^2\mid B_m(h),\quad h^2-2\equiv 2r\bmod p .
\end{equation}
\end{lemma}
\begin{proof}
List the old points by Lemma~\ref{lem:directions122}.
Every value \(Y^2-m\) in this finite list is nonzero.
Take \(p>7\) splitting completely in \(M_m\), away from
\(2m(m-1)\), the allowed denominator primes and the
rational primes under the supports of all those values.
Chebotarev~\cite{Cheb51} gives arbitrarily many choices.
Take a root \(h_0\) of \(B_m\) modulo \(p\), and put
\(r\equiv(h_0^2-2)/2\bmod p\). Then \(r^2\equiv m\bmod p\).
No old point can meet the congruence on \(Y\). Lifting
\(h_0\) as a simple root gives \eqref{eq:p122}.

Away from \(p\) and over the reals take the origin in
the original coordinates. The derivative in \(V\) is \(p\).
At \(p\), choose \(\xi\) modulo \(p\) satisfying
\(\xi^2-h_0\xi+1=0\), possible since \(d(h_0)\)
is a nonzero square there. Then
\(X=\xi^2,\ Y=r\) satisfies the cubic, since
\(X+1/X=h_0^2-2=Y+m/Y\) in the residue field.
Moreover \(X\ne\pm1\) since \(m\not\equiv1\bmod p\).
The derivative in \(X\) is \(XY(1-X^{-2})\) there.
This is a unit, also after multiplication
by \(2\xi\) if one uses \(\xi\) as parameter.
Hensel's lemma gives the required local points.
\end{proof}

The same identities provide global points. For an integer
\(h>2\) with \(B_m(h)>0\), define
\begin{equation}\label{eq:pair122}
 \xi=\frac{h+\sqrt{d(h)}}2,\qquad X=\xi^2,\qquad
 Y=\frac{h^2-2+\sqrt{B_m(h)}}2 .
\end{equation}
The elements \(\xi,Y\) are integral by their monic quadratic
equations. Under \eqref{eq:p122} the coordinate
\(V=(Y-r)/p\) is integral as well. Indeed
\(\sqrt{B_m(h)}/p\) is integral, two is a unit at \(p\),
and there is no denominator elsewhere. We have identically
\[
               X+1/X=h^2-2=Y+m/Y.
\]
Changing either square-root sign gives another point.
The problem is to introduce both roots without creating
points on any of the other assigned cubics.

\section{A quartic with bounded real projections}
\subsection{A change of plane model}

Use \(m,p,r\) as above with \(m>4\), and write
\(Y=r+pV\). In particular \(m>4\),
\(p>7\) and \(p\nmid m(m-1)\). Set
\begin{equation}\label{eq:model123f}
 A(u,Y)=u(u-m)Y^2+m^2(1-u),\qquad G(u,Y)=u^2+Y^2 .
\end{equation}

\begin{lemma}\label{lem:model123f}
Over every characteristic-zero field the equations
\(\Phi_m(X,Y)=0\) and \(A(u,Y)=0\) are isomorphic by
\[
             u=1+X(X-Y),\qquad X=uY/m .
\]
They correspond bijectively over any integrally closed
domain of characteristic zero. Over \(\mathbb R\) one has
\(A\ge-m^2G/4\).
\end{lemma}
\begin{proof}
The cubic says \(Yu=mX\) for the displayed \(u\).
Conversely \(A=0\) gives \(X^2-XY=u-1\) for \(X=uY/m\).
These identities give both compositions, even when \(Y=0\).
In the fraction field of the domain the inverse coordinate
\(X\) satisfies the monic equation \(X^2-YX+1-u=0\).
Finally,
\[
       A+\tfrac14m^2G=(u-m/2)^2Y^2+\tfrac14m^2(u-2)^2 .
\]
\end{proof}

For \(h\ge1\) take
\[
          M=p(m^2-1)(16hm^2+1).
\]
Thus \(M\) is prime to \(m\), divisible by \(p\), and
\(M>16hm^2\). Moreover \(6\mid mM\). Choose \(d_1=1\), and independently choose
\(d_i\in\{1,M\}\) for \(2\le i\le h\). Let \(s\) be the
number of indices with \(d_i=M\). Put
\begin{equation}\label{eq:lift123f}
 \begin{aligned}
    B(\mathbf Z)&=\sum_{i=1}^h(MZ_i^2-d_i Z_i),\\
    F(u,V,\mathbf Z)&=A(u,r+pV)+G(u,r+pV)B(\mathbf Z).
 \end{aligned}
\end{equation}
Its total degree in the \(h+2\) unknowns is four. The
coefficients are integer polynomials in the three computed
parameters \(m,p,r\). The dependence of those parameters on
the program and input remains computable.

\begin{theorem}\label{th:lift123f}
At any zero of \(F\) in totally real algebraic integers,
the coordinates with \(d_i=1\) vanish and those with
\(d_i=M\) belong to \(\{0,1\}\). The projection to \(A=0\)
has exactly \(2^s\) lifts per point over every unital subring
of \(\mathcal T\).

Every such quartic is smooth and geometrically integral
as an affine hypersurface. Its real zeros have bounded
projection onto all \(h\) added coordinates. For every finite
set of rational primes there are infinitely many rational
points integral and smooth modulo all those primes at once.
\end{theorem}

\begin{proof}
At a real zero \(G\) is positive, since \(A(0,0)=m^2\).
Hence the lemma gives the uniform bound
\begin{equation}\label{eq:real123f}
    \sum_{i=1}^h (Z_i^2-d_i Z_i/M)\le m^2/(4M)<1/64 .
\end{equation}
Completion of squares proves boundedness. For a point in
one of the stated domains the inequality holds at every
embedding of a finite totally real field of definition.
Take the normalised trace. For \(d_i=1\) one has
\[
       Z_i^2-Z_i/M\ \ge\ Z_i^2/2-1/(2M^2).
\]
If \(Z_i\ne0\), the normalised trace of \(Z_i^2\) is at
least one by the arithmetic-geometric mean inequality and
integrality of its norm. Thus the summand has normalised
trace greater than \(1/4\). For \(d_i=M\) the summand
\(v=Z_i(Z_i-1)\) is an algebraic integer with every conjugate
at least \(-1/4\). If nonzero its normalised trace is at
least \(1/2\). Indeed each conjugate \(x\) satisfies
\(|x|\le x+1/2\), and the arithmetic mean of the absolute
values is at least one by the norm. It follows from
\eqref{eq:real123f} that \(Z_i=0\) when \(d_i=1\), and
\(Z_i\in\{0,1\}\) when \(d_i=M\).

All these choices make \(B=0\), proving the count.

For smoothness we may work in \((u,Y,\mathbf Z)\) over
\(\overline{\mathbb Q}\). At a common zero of \(A,G\),
we have \(Y\ne0\), and on \(G=0\) we have
\[
          A=-(u^2-m)(u^2-mu+m).
\]
The roots are distinct for \(m>4\). Indeed the second
factor has discriminant \(m(m-4)\), and a common root
would give \(u=2,\ m=4\). The coordinate \(u\) is a
parameter on \(G=0\) there. Thus the gradients of \(A,G\)
are independent and \(\nabla A+B\nabla G\ne0\).

When \(G\ne0\), the \(Z_i\)-derivatives at a singularity
would give \(Z_i=d_i/(2M)\) for all \(i\). Put
\[
              C=\sum_i d_i^2/(4M).
\]
The remaining singularity conditions would give a singular
point of
\[
       A-CG=\big(u(u-m)-C\big)Y^2+m^2(1-u)-Cu^2=0 .
\]
At \(Y=0\) the last quadratic in \(u\) has discriminant
\(m^4+4Cm^2>0\). Otherwise both the coefficient of \(Y^2\)
and the constant term must vanish. This implies
\((u^2-m)(u^2-mu+m)=0\) and \(C=u(u-m)\).
The only positive candidate is \(m(1+\sqrt m)\).
But \(C=h/(4M)<1\) when \(s=0\), and \(C\ge M/4>m(1+\sqrt m)\)
when \(s>0\). Thus there is no singularity.

For geometric integrality complete the squares over
\(\overline{\mathbb Q}(u,Y)\), obtaining
\[
          \sum_i (Z_i-d_i/(2M))^2=(C-A/G)/M .
\]
The right side has a simple pole along either linear
factor of \(G\), since \(A(0,0)\ne0\). For \(h=1\)
this excludes a square. For \(h\ge2\) the homogenised
quadric has rank \(h+1\ge3\). The coefficients of \(F\)
as a polynomial in the \(Z_i\) are coprime because
\(\gcd(A,G)=1\), so the same irreducibility holds in the
polynomial ring.

Finally use the section \(u=0\) with \(Z_i=0\) for \(i>1\).
With \(W=Y Z_1\) the equation reduces to
\(m^2+MW^2-YW=0\). For any positive integer \(W\) set
\begin{equation}\label{eq:section123f}
        Y=\frac{m^2+MW^2}{W},\quad
        V=\frac{Y-r}{p},\quad Z_1=\frac W Y .
\end{equation}
At \(p\) take \(W\equiv m^2/r\bmod p\). This gives
\(Y\equiv r\bmod p\) and \(F_{Z_1}\equiv-Y^2\not\equiv0\bmod p\).
At every other prescribed prime \(q\), choose \(W\) a unit
with \(m^2+MW^2\not\equiv0\bmod q\). Such a choice is
automatic for \(q\mid mM\), which includes two and three,
since \(m,M\) are coprime. At all other primes at most
two of the \(q-1\) nonzero residues are excluded.
If \(q\mid m\) then \(MZ_1\equiv1\bmod q\), so
\(F_{Z_1}=Y^2(2MZ_1-1)\) is a unit.
For \(q\nmid m\), still with \(q\ne p\), if \(q\ne2\)
the derivative \(F_V=-2pm^2/Y\) on this section is a
unit. At two with \(m\) odd use \(F_{Z_1}\) again.
The Chinese remainder theorem provides infinitely many
choices of \(W\) meeting all these conditions, recovered
from the points by \(W=Y Z_1\).
\end{proof}

\section[Orders in all number fields]{Orders in all number fields}
\label{sec:orders139}

Fix a computable algebraic closure \(\overline{\Q}\),
let \(\mathcal I\) be its ring of algebraic integers,
and write \(\Q^{\rm tr}\) for the field of totally real
algebraic numbers. Put \(\mathcal T=\mathcal I\cap\Q^{\rm tr}\).
For a finite set \(S\) of rational primes write \(A[S^{-1}]\)
for the ring obtained from \(A\) by inverting these primes.
All indices of orders below are additive indices.
Effective Northcott for a set means an algorithm listing its
members up to any prescribed bound on absolute multiplicative
height. There is no bound on the degrees of the number
fields in the following theorem.

\begin{theorem}\label{th:orders139}
There is a decidable Galois-invariant unital subring
\(R\subset\mathcal I\). Put \(R^+=R\cap\mathcal T\).
It has the following properties.
\begin{enumerate}
\item For every number field \(K\), \(R\cap K\) is a
computable order in \(K\). The fraction fields of \(R\)
and \(R^+\) are \(\overline{\Q}\) and \(\Q^{\rm tr}\).
Every \(R[S^{-1}]\) has decidable membership and effective
Northcott, uniformly in the finite set \(S\).
\item The primes dividing at least one index
\([\mathcal O_K:R\cap K]\) form a recursive sequence
\(p_1^*<p_2^*<\cdots\). Given any computable function
\(f\) one can carry out the construction with
\(p_i^*>f(i)\) for every \(i\). The same sequence is
obtained by considering only totally real \(K\).
\item Given \(S\), a program \(j\) and input \(e\), one
can compute three positive integers \(m,p,r\), with
\(m>4,\ p>7\) prime and \(0<r<p\), such that the cubic
\[
             \Phi_m(X,r+pV)=0,\qquad
             \Phi_m(X,Y)=XY(X-Y)+Y-mX
\]
has a partition by the distinct outputs of \(W_j(e)\)
over every ring
\[
                   R^+\subseteq A\subseteq R[S^{-1}].
\]
In the largest ring each group is finite and effectively
listable given the output. Each contains an orbit of four
points in \((R^+)^2\) with the two coordinates generating
distinct real quadratic fields. The lists over \(A\) are
effective when membership in \(A\) is decidable.
\item In each arity \(n\ge3\) the same parameters give a
smooth geometrically integral affine quartic with the
partition property over every common ring
\[
                R^+\subseteq A\subseteq
                         R[S^{-1}]\cap\mathcal T .
\]
The quartics have infinitely many rational points integral
and smooth modulo any prescribed finite set of primes
simultaneously. The cubic has smooth projective closure
and smooth integral points locally at every prime.
\end{enumerate}
\end{theorem}

In particular, fixing \(A=R^+\), three or four variables
may all range over a single ring which meets \emph{every}
totally real number field in an order. The coefficient
rule here is computable. Its dependence on a program
and its input is not asserted to be polynomial.

\subsection{Two residue conditions for each input}

Here are the facts about the cubic used in the construction.
Write \(s=X-Y\). The discriminants for fixed \(X,Y,s\)
are respectively
\[
 (X^2+1)^2-4mX^2,\qquad
 (Y^2+m)^2-4Y^2,\qquad (s^2+1+m)^2-4m .
\]
At an odd prime \(q\nmid m(m-1)\) where both \(m,1-m\)
are nonsquares, none vanishes in \(\F_q\).
This includes \(X=0\) and uses
\((Y^2+m)^2-4Y^2=((Y-1)^2+m-1)((Y+1)^2+m-1)\).
As in Lemma~\ref{lem:directions122}, over a fixed number
field the \(S\)-integral points are effectively listable,
and with only finitely many quadratic extensions excepted,
every new point has one of \(X,Y,X-Y\) in the old field.
The crucial change concerns how we exclude such a point.
We impose a congruence on an order instead of requiring
a different field ramification condition at every step.

\begin{lemma}\label{lem:residue139}
Suppose \(K'/K\) is quadratic with involution \(\sigma\),
and \(A'\) is an order of \(K'\). At a prime above the
odd prime \(q\) just described suppose all \(x\in A'\)
reduce to elements of \(\F_q\) and
\(x-\sigma x\) reduces to zero. If \(q\notin S\), then
no point of \(\Phi_m=0\) over \(A'[S^{-1}]\) outside
\(K^2\) has any of the three projected coordinates in \(K\).
\end{lemma}
\begin{proof}
The two congruences persist on inverting \(S\).
If a projection is fixed, the two distinct conjugate
points give distinct roots of the same quadratic over
\(K\). A vanishing leading coefficient for a projection
on the cubic gives only the origin, so there is no
degree drop in characteristic zero. The discriminant
is the square of the leading coefficient times the
squared difference of those roots. This expression
vanishes on reduction, a contradiction.
\end{proof}

To prepare a new input we shall use two new primes, each
split completely in a prescribed finite Galois extension.
Choose them larger than 200, in particular different
from two, three, five and seven. At each such prime
\(q\) one can choose \(m\bmod q\) with
\begin{equation}\label{eq:choice139}
   \chi_q(m)=\chi_q(1-m)=-1,\qquad
                   \chi_q(49-4m)=1 ,
\end{equation}
where \(\chi_q\) is the quadratic character. Indeed sum
\((1-\chi_q(m))(1-\chi_q(1-m))(1+\chi_q(49-4m))\).
The three linear sums vanish, the three quadratic sums
have absolute value one (complete the square), and the
cubic sum has absolute value at most \(2\sqrt q\) by
the Hasse bound on the smooth cubic double cover.
The linear factors have distinct zeros. Discarding those
three arguments costs at most 24, leaving a positive sum.
We also arrange that five is a square at both primes.

Use the polynomials
\[
        d(h)=h^2-4,\qquad B_m(h)=(h^2-2)^2-4m.
\]
For a fixed \(m>4\) there is a finite Galois extension
\(M_m\) over which all roots of \(B_m\), all square roots
of \(d\) evaluated there, and \(\sqrt{1-m}\) are defined.
Outside primes dividing \(2m(m-1)\), complete splitting
gives a simple root of \(B_m\) with \(d\) a nonzero square
there. These assertions follow by factoring \(B_m\) over
the field of \(\sqrt m\). What matters at the two primes
of an index \(i\) is the following table. Zero is included
among squares in this table.
\begin{center}
\small
\begin{tabular}{@{}lll@{}}
\toprule
label being served & first prime \(q_i\) & second prime \(s_i\)\\
\midrule
\(m_i\)&\(h=3\)&\(h=3\)\\
earlier \(m\)&\(h=2\)&\(B_m(h)=0\), \(d(h)\) square\\
later \(m\)&\(h=2\)&\(h=2\)\\
\bottomrule
\end{tabular}
\end{center}
For the first row \(d(3)=5\) and \(B_{m_i}(3)=49-4m_i\).
For the second row choose \(q_i,s_i\) split in the
fields \(M_m\) of every earlier label, so
\(B_m(2)=4(1-m)\) is a square and the indicated root
at \(s_i\) exists. For the last row impose \(m\equiv1\)
at every earlier pair when choosing any new label.
Thus both radicands always reduce to squares, and
when \(m\ne m_i\) the first vanishes at \(q_i\)
and the second at \(s_i\). These two properties have
different uses in the proof.

\subsection{Passing to a larger order}

If \(A\) is an order in a number field \(K\) and \(D\)
is a finite set of primes, define
\[
  A^{(D)}=\{x\in\mathcal O_K:nx\in A\text{ for some positive }
                        n\text{ prime to all primes in }D\}.
\]
This is an order and its index is supported on \(D\).
Indeed \(A^{(D)}/A\) is the sum of the primary parts
of \(\mathcal O_K/A\) at the primes outside \(D\).
This also computes it by integral linear algebra.
Any residue or equality of residues modulo a place over
a member of \(D\) persists under this operation if it
held on \(A\), since multiplication by \(n\) is invertible
on the residue field.

At all stages our current field \(K\) is finite Galois
over \(\Q\) and \(A\) is an invariant order whose index
is supported on the primes \(D\) already in the table.
For every \(q\in D\) and every prime above it the residues
of \(A\) belong to \(\F_q\). Each extension \(K'/K\) with
new order \(A'\) will satisfy
\begin{equation}\label{eq:intersection139}
                     A'\cap K=A .
\end{equation}
It follows by clearing denominators that
\(A'[S^{-1}]\cap K=A[S^{-1}]\) for every \(S\).

\begin{lemma}\label{lem:orderstep139}
For any currently assigned input with label \(m,p,r\),
one can enlarge \(K,A\) in two quadratic steps so that
the following hold.
\begin{enumerate}
\item The conditions just listed persist, with the same \(D\).
\item The selected cubic acquires four points as in
Theorem~\ref{th:orders139}(iii). No other assigned cubic
acquires any new point in the order with its own finite
set of primes inverted.
\item Given \(H_0\ge1\), every element of the enlarged
field outside \(K\) has height greater than \(H_0\).
\end{enumerate}
Here the data include the congruence of \eqref{eq:p122}
at \(p\), and all the marking primes \(p\) are outside
\(D\). Each pair \(q_i,s_i\) lies outside its own set
\(S_i\).
\end{lemma}
\begin{proof}
Use the table to prescribe \(h\) modulo all primes in
\(D\), and use \eqref{eq:p122} modulo \(p^2\).
Take fresh odd primes \(q_*,s_*\) outside the table,
all marking and denominator primes, and the ramification
of \(K\), both larger than \(16 H_0^8\), with \(s_*\)
split completely in \(M_m\). Avoid also \(2m(m-1)\).
Prescribe \(h\equiv2+q_*\bmod q_*^2\) and a lift of a
simple root modulo \(s_*\) such that
\(s_*\Vert B_m(h)\). Then \(q_*\Vert d(h)\) and
\(d(h)\) is a unit square at \(s_*\).
All choices are possible by the Chinese remainder theorem
and Chebotarev~\cite{Cheb51}. Take a positive solution
\(h_1>2\). Write
\[
 K_1=K(\sqrt{d(h_1)}),\qquad
 \xi_1=(h_1+\sqrt{d(h_1)})/2,\qquad
 A_1=(A[\xi_1])^{(D)} .
\]
The first extension is quadratic by ramification at
\(q_*\). The new generator is a unit and its conjugate
is \(h_1-\xi_1\). The ring \(A[\xi_1]\) is free with
basis \(1,\xi_1\) over \(A\). Thus an old field element
in \(A_1\) has a multiple by an integer prime to \(D\)
in \(A\), and is in \(A\) since its index is supported
on \(D\). This proves \eqref{eq:intersection139}.
Every residue of the generator at a table prime lies
in the prime field, and at \(q_i\) for each other input
it agrees with its conjugate. These properties persist
on \(A_1\), as does Galois invariance.

For every other assigned input test whether there is a new
solution with coordinates in \(A_1[S_i^{-1}]\). This is
effective by Lemma~\ref{lem:directions122}, enumerating the
points over the full ring of \(S_i\)-integers of \(K_1\)
and testing the coordinate \(V=(Y-r_i)/p_i\) as well as
\(X\) for membership in the localised order. Such membership
reduces to integral linear algebra after clearing the
denominators supported on \(S_i\). More explicitly the
remaining class in \(\mathcal O_{K_1}/A_1\) must have
order supported on \(S_i\).
A new order point would be a new field point by
\eqref{eq:intersection139}. It has \(X,Y\) in the localised
order, so Lemma~\ref{lem:residue139} at \(q_i\) excludes
all three old projections. Only finitely many quadratic
extensions can therefore fail the tests. On failure take
\(q_*\) larger, unramified also in all failed first fields,
and try again. This gives distinct first fields and terminates.

Keep the successful \(K_1,A_1\) fixed. Let \(N\) be the
product of the coprime moduli in the choices of \(h_1\).
For positive integers \(n\) set
\[
    \xi=\xi_1^n,\qquad h=\xi+\xi^{-1}.
\]
The integers \(h\) increase strictly. Restrict \(n\) to
one modulo the order of the matrix
\(\left(\begin{smallmatrix}h_1&-1\\1&0\end{smallmatrix}\right)\)
in \({\rm GL}_2(\Z/N\Z)\). Taking traces proves
\(h\equiv h_1\bmod N\). For large \(n\), \(B_m(h)>0\).
Take
\[
 \begin{aligned}
  K_2&=K_1(\sqrt{B_m(h)}),&
  Y&=(h^2-2+\sqrt{B_m(h)})/2,\\
  V&=(Y-r)/p,& A_2&=(A_1[V])^{(D)} .
 \end{aligned}
\]
The second extension is quadratic since \(s_*\) is unramified
in \(K_1\) and \(s_*\Vert B_m(h)\). The number \(V\)
is integral by \eqref{eq:p122} and \eqref{eq:pair122}.
Its rational conjugate is \((h^2-2-2r)/p-V\), an integer
translate of \(-V\). Thus the same free-basis argument
applies. The table gives prime-field residues of \(V\)
everywhere required, and equality with its conjugate at
\(s_i\) for every other input. Here \(p\notin D\) matters.
The second tests now use Lemma~\ref{lem:residue139} at
\(s_i\), with \(K_1\) as the fixed ground field.

These tests also terminate. For each fixed nonzero rational
square class, membership of \(B_m(h)\) in that class gives
an integral point on \(aZ^2=B_m(h)\) for a fixed squarefree
integer \(a\). There are only finitely many by
\cite[Theorem~2.2]{BEG}. Only finitely many rational
square classes become trivial in \(K_1\), by finiteness
of its quadratic subfields. Thus a single exceptional
second extension accounts for only finitely many trials.
The selected points are \(X=\xi^2\) and the indicated \(V\),
with independent conjugations. They belong to \(A_2\)
and are totally real. Neither coordinate is old over \(K\).
Indeed \(\xi-\xi^{-1}\) differs from \(\sqrt{d(h_1)}\)
by a nonzero rational integer factor and
\(X-X^{-1}=h(\xi-\xi^{-1})\), while \(V\notin K_1\).
The independent quadratic extensions give the required orbit.

To check heights at either step let \(J(\sqrt a)/J\)
be the extension and \(l=q_*\) or \(s_*\) the indicated
prime. For \(x\) outside \(J\) and its relative conjugate
\(x'\), \((x-x')^2\) is \(a\) times a nonzero square in
\(J\). Its valuations at every prime of \(J\) over \(l\)
are odd, since \(l\) is unramified in \(J\) and divides
\(a\) exactly once. The sum of the weighted absolute
local logarithms at these places is at least \(\log l\).
By the product formula and the height inequality for a sum,
\[
        \log l\le 2\log H((x-x')^2)
                        \le8\log H(x)+4\log 2 .
\]
This gives (iii), and the preceding verifications give
(i) and (ii).
\end{proof}

\subsection{Inserting arbitrary algebraic integers up to a multiple}

\begin{lemma}\label{lem:fill139}
Let finitely many inputs be assigned and let \(K'/K\)
be any finite extension with \(K'\) Galois over \(\Q\).
Suppose \(q\in D\) is outside all currently assigned
sets \(S_i\) and outside a further finite set \(S_0\).
For every \(H_0\ge1\) one can extend the order to \(K'\)
with \eqref{eq:intersection139}, preserving all table
conditions and introducing no new solution at any assigned
input over its localised order. No new element of height
at most \(H_0\) enters after inverting \(S_0\).
\end{lemma}
\begin{proof}
Use
\[
         A'= A+N\mathcal O_{K'},\qquad
 N=[\mathcal O_K:A]\left(\prod_{p\in D}p\right)q^t
\]
with an integer \(t\ge1\). This is an invariant order,
has index supported on \(D\), preserves the residue
conditions and intersects \(K\) in \(A\).
The last assertion follows from
\(N\mathcal O_K\subset A\).

Consider any \(S\) avoiding \(q\) and \(x\in A'[S^{-1}]\)
outside \(K\). Some automorphism \(\sigma\) over \(K\)
moves it. At every place above \(q\),
\(\nu(x-\sigma x)\ge t\) with \(\nu(q)=1\).
The total contribution of those places to the logarithmic
height of \((x-\sigma x)^{-1}\) thus gives
\[
                 q^t\le H(x-\sigma x)\le 2H(x)^2 .
\]
This proves the height claim on taking \(q^t>2H_0^2\).
For each assigned cubic, list its points over the full
\(S_i\)-integers of \(K'\) by Lemma~\ref{lem:directions122}
and filter for the integrality of \(V=(Y-r_i)/p_i\)
outside \(S_i\). Take \(H_0\) also larger than all the
heights of the resulting \(X,V\). The same inequality
then excludes all new coordinates simultaneously.
Old field points cannot enter by \eqref{eq:intersection139}.
\end{proof}

\subsection{The construction and its uniformity}
\begin{proof}[Proof of Theorem~\ref{th:orders139}]
Enumerate triples \((S_i,j_i,e_i)\) with \(S_i\) a finite
set of rational primes. Begin at \(\Q,\Z\). At stage \(i\ge1\)
make one new assignment as follows. Choose the pair
\(q_i<s_i\) split completely in the compositum of the old
field, \(\Q(\sqrt5)\), and the fields \(M_m\) of all
earlier labels. Avoid all earlier marking primes and
all primes dividing any earlier \(2m(m-1)\).
Take both primes larger than all previous table primes,
all primes in \(S_1,\ldots,S_i\), and
\(200+i+|f(2i-1)|+|f(2i)|\).
They can be found by search by Chebotarev. Choose \(m_i>4\)
as in \eqref{eq:choice139} at both new primes and one
modulo every earlier table prime. We can increase \(m_i\)
along this progression until it exceeds all earlier labels.
In particular \(\sqrt{m_i}\notin K\), since \(q_i\)
splits completely there. Now use Lemma~\ref{lem:mark122}
to select \(p_i,r_i\) and the class modulo \(p_i^2\),
avoiding also all table primes. The full \(S_i\)-integers
of the current field have no solution at this assignment.
The new table conditions already hold since the new pair
splits in \(K\). Include it in \(D\).

Insert the next field in an effective exhaustive list of
finite normal extensions of \(\Q\) by taking the compositum
with the current field and using Lemma~\ref{lem:fill139}.
Take \(q=q_i\) and \(S_0\) all rational primes at most \(i\).
The table primes increase and \(q_i>i\).
Dovetail the assigned computations and serve at most one
new distinct output at this stage, in a fair queue, by
Lemma~\ref{lem:orderstep139}. At both operations use
\(H_0\ge2^i\). All stages terminate. Each field and order
has a finite effective presentation, so the assignments
are computable even though the list of exceptions in
Levin's theorem is not used as an algorithm.

Let \(R\) be the union of the orders. The fields exhaust
\(\overline{\Q}\), and the intersections in
\eqref{eq:intersection139} persist. Given any number
field, find a layer containing it and intersect the order
there with that field by lattice operations. This gives
the promised order. In particular a nonzero integer
multiple of each algebraic integer lies in \(R\).
The two fraction field assertions follow, as does
decidability of membership, also after inverting any fixed
finite \(S\). For a given height bound \(B\), run to a stage
\(i\) beyond all primes of \(S\) with \(2^i>B\).
Later insertions and output steps introduce no new elements
of \(R[S^{-1}]\) of height at most \(B\) by the two lemmas.
Use the coefficient bound \(2^d\max(1,B)^d\) on minimal
polynomials of degrees at most the field degree \(d\)
in that layer, and test the finitely many candidates.
This proves the effective Northcott assertion for the
ring with the allowed denominators, even though its
fraction field does not have Northcott.

No prime outside the table can divide an index, since
the order in a subfield maps by inclusion to the ambient
lattice quotient after taking its own quotient. More
explicitly, \(\mathcal O_J/(J\cap A)\) injects into
\(\mathcal O_K/A\) for \(J\subset K\).
Conversely, at a table prime \(q\), take a positive integer
\(b\) nonsquare modulo \(q\). In \(\Q(\sqrt b)\) the
residue field above \(q\) has order \(q^2\), whereas all
elements of \(R\) reduce to \(\F_q\). Thus \(q\) divides
the additive index there. This proves the exact support
assertion even in totally real fields. Listing the successive
pairs in order decides membership in this support.

For each output let its group consist of all solutions
that first enter the upper localised order during its two
quadratic steps, including any at the intermediate step.
They have finite computable lists, by the full-field
enumeration and membership test above. Every solution
appears at a finite stage, and no stage other than a
service at this input can introduce it. The specified
four points are in \(R^+\). Intersect the lists with any
of the indicated intermediate rings. Each group survives,
proving (iii).

For (iv) use \eqref{eq:model123f} and \eqref{eq:lift123f}
with all \(d_i=1\). The trace argument of
Theorem~\ref{th:lift123f} works over every totally real
ring of algebraic integers. Thus each added variable
must vanish. In the upper domain
\(B=R[S^{-1}]\cap\mathcal T\) the inverse
\(X=uY/m\) in Lemma~\ref{lem:model123f} is valid, which
requires some care for an order. The monic equation
\(X^2-YX+1-u=0\) gives integrality in the containing
number field. Also \(m\) is prime to every table prime,
by its choices at earlier primes, its own pair, and the
avoidance for later pairs. In every finite layer containing
the coordinates, the integral quotient by the order has
index prime to \(m\). Since \(mX\in R[S^{-1}]\), clearing
these denominators and using that quotient proves
\(X\in R[S^{-1}]\). Hence \(X\in B\). The full list
over \(B\) follows from the cubic by filtering.
For smaller rings only the forward integral map is needed
to retain the four specified points. The geometric and
local calculations of Theorem~\ref{th:lift123f} use only
\(m>4,\ p>7,\ p\nmid m(m-1)\), and \(0<r<p\), as here.
\end{proof}

\begin{corollary}\label{cor:finitechange139}
For each finitely generated subring extension
\(A=R^+[\beta_1,\ldots,\beta_k]\) in \(\mathcal T\),
the existence problem for the quartics of
Theorem~\ref{th:orders139} in any fixed arity at least
three is computably enumerable complete even with a
promise of finitely many solutions. For the cubics the
same conclusion holds for such extensions in
\(\overline{\Q}\), allowing arbitrary algebraic generators.
The reductions are uniform in the generators.
\end{corollary}
\begin{proof}
For each generator compute a nonzero integer multiple
belonging to \(R\) and take the union \(S\) of the
supports of the multipliers. The inclusion in the relevant
upper ring follows. Use a program printing once on
acceptance of a complete computably enumerable set.
The converse enumeration needs only an enumeration of
\(A\), provided by the generators and the decidable
base ring. In particular, adjoining the whole ring of
integers of any one totally real number field is allowed.
\end{proof}

\begin{corollary}\label{cor:threshold139}
Over \(R^+\) the least degree giving an undecidable
existence problem for single equations under a promise
of finitely many solutions is three. If one also requires
some nonzero rational linear form to be bounded on the
real zero set and fixes any arity at least three, the
least degree is four.
\end{corollary}
\begin{proof}
In the proof of Proposition~\ref{prop:lower122} the
field Northcott hypothesis is used only at the last
finite enumeration of possible coordinates. All height
bounds there are independent of the degree of the field
of a solution. Thus effective Northcott of the decidable
ring itself suffices. The same applies in the proof of
Proposition~\ref{prop:projection123f}, since one lists
only values of an integral linear form on points of the
ring and uses the preceding quadratic test on the
fibres. These hypotheses hold for \(R^+\).
The upper bounds follow by the preceding corollary and
the bounded real projection in Theorem~\ref{th:lift123f}.
\end{proof}

\section{Lower degrees under a finiteness promise}
\subsection{A degree threshold under a finiteness promise}

\begin{proposition}\label{prop:lower122}
Let \(K\) be an algebraic extension of \(\Q\) with effective
Northcott. Let \(R\subseteq K\) be a unital subring with
decidable membership. For a single polynomial of degree
at most two over \(R\), in any positive number of variables,
one can compute a finite list of zeros in \(R\) containing
all the zeros if their number is finite. In particular,
existence is decidable under a finiteness promise.
\end{proposition}
\begin{proof}
Handle constants directly and test the roots in one variable.
Assume henceforth that there are at least two variables.
If the linear term vanishes on a nonzero radical direction
of the quadratic part, scale this direction into \(R\)
and translate a solution by integer multiples of it.
In the other singular case a radical coordinate occurs
linearly with nonzero constant coefficient. Solve for it
and vary another coordinate, starting at the given solution.
The original coordinates are polynomials in the variation
parameter, with constants in \(R\) and other coefficients
in its fraction field. Taking integer multiples of a common
nonzero denominator in \(R\) gives infinitely many solutions
from one. Thus we can return the empty list in these cases.

Now complete the square over the coefficient field \(J_0\),
writing the equation as
\[
          q(t)=t^{\mathsf T} B t=k,\qquad t=x-x_0 ,
\]
with \(B\) symmetric and invertible. Always test the centre
\(x_0\). We give a computable height bound for every other
solution when the zero set is finite.

If \(k=0\), a noncentral solution generates infinitely
many by scaling about the centre by \(1+hn\), where
\(n\in\Z\) and \(0\ne h\in R\) clears the denominators of
\(x_0\). We may assume \(k\ne0\).

Suppose \(x\ne x_0\) is a solution. Let \(J\) be the number
field generated by the coefficients and coordinates of \(x\). Let \(A\) be the ring these elements generate over \(\Z\), and
\(D\) the set of finite places of \(J\) at which some generator
has a pole. Then for some positive integer \(N\),
\begin{equation}\label{eq:conductor122}
         N\mathcal O_{J,D}\subseteq A\subseteq\mathcal O_{J,D}.
\end{equation}
Indeed \(A\mathcal O_J=\mathcal O_{J,D}\). The fractional
ideal generated over \(\mathcal O_J\) by one and the generators
is a product of negative prime powers with support \(D\).
All its powers lie in \(A\mathcal O_J\) and their union
is \(\mathcal O_{J,D}\). An integral basis of \(\mathcal O_J\)
lies in the rational span of \(A\) since \(\Q A=J\).
Clearing denominators gives \eqref{eq:conductor122}.

If \(q\) is isotropic at any infinite place or any place in
\(D\), we will produce an infinite orbit in \(R\), with one binary
exception specified below.
At the chosen completion take a hyperbolic plane on which
the orthogonal projection of \(t\) is nonzero. Indeed the
isotropic vectors span the whole space. If \(e,f\) are
isotropic with bilinear pairing one, then
\(e+z-q(z)f/2\) is isotropic for every \(z\) perpendicular
to both. Choose an isotropic vector pairing nontrivially
with \(t\) and complete it to a hyperbolic pair.
Nondegeneracy, splitness and nonzero projection are open
conditions on the pair of basis vectors. For splitness
use that the negative determinant is a nonzero square.
Approximation gives a plane over \(J\) satisfying these
conditions at the chosen place. In dimension at least three
we can require at the same time that the plane be nonsplit
over \(J\). At another finite place of odd residue characteristic
with good reduction, prescribe an anisotropic plane modulo
that place. Indeed choose a vector of nonzero norm and
then a vector in its nondegenerate perpendicular space with
norm making the negative determinant a nonsquare. A
nondegenerate form of rank at least two over an odd finite
field represents every nonzero scalar, by intersecting two
suitably translated and scaled square sets of size \((q_v+1)/2\) in
the field of size \(q_v\). Lift the pair and apply weak
approximation at the two places.

Over \(J\) the plane form is a scalar multiple of the
norm of a quadratic \'etale algebra. Its group of norm-one
units, allowing poles only above \(D\), has positive rank except in the case below.
In the field case subtract the two ranks given by the
unit theorem~\cite[Theorem 5.11]{Cheb51}. The difference
counts the places splitting among the infinite places and
\(D\), and the norm image contains the squares of the base
units. In the split algebra use
\((\varepsilon,\varepsilon^{-1})\) with \(\varepsilon\)
a unit of infinite order in \(\mathcal O_{J,D}\). By
the same rank formula the only exception has \(D\) empty
and \(J=\Q\) or an imaginary quadratic field. By our
choice of plane this exception can arise only in dimension
two, with \(q\) split over \(J\).

Multiply the projected component by powers of a norm-one
unit of infinite order and fix the orthogonal complement.
In the original coordinates, the displacement from \(x\)
is a fixed \(J\)-linear function of the unit power minus
one. Clear denominators in the images of an integral
basis of the quadratic algebra over \(\Z\) before
localisation by an integer \(M_0>0\). This basis spans the
localised integral algebra over \(\mathcal O_{J,D}\).
Infinitely many powers are one modulo \(NM_0\) in that
algebra since the quotient is finite. The displacements
then lie in \(N\mathcal O_{J,D}\) coordinatewise. Hence
the points belong to \(R\) by \eqref{eq:conductor122}.
They are distinct even for a nonzero component on a split
isotropic line. This proves the orbit assertion when the unit exists.

The binary exception admits a separate effective bound.
Factor \(q=\ell_1\ell_2\) into independent linear forms
over its splitting field over \(J_0\), of degree at most
two over \(J_0\). This field embeds over \(J_0\) into any
exceptional \(J\). Choose an integer \(C>0\) so that
both affine forms \(C\ell_i(x-x_0)\) have integral coefficients.
As \(D\) is empty, their values are nonzero algebraic
integers in \(J\) with product \(C^2 k\).
In \(\Q\) and imaginary quadratic fields every nonzero
algebraic integer has modulus at least one at every embedding.
Thus both values have modulus at most \(|C^2 k|\) at that
embedding. Inverting the two linear forms and taking the
maximum over embeddings gives an effective height bound
for the integral \(x\). In the binary case include this
search whenever the bound could apply, regardless of whether
the unknown \(J\) is exceptional.

Outside this exception a finite zero set with a noncentral
solution forces
all embeddings of \(J\) to be real and the form to be
definite at each. Using the finitely many embeddings of
\(J_0\) gives effective bounds for the absolute values
of all conjugates of \(x\), by positive definite linear
algebra. If \(J_0\) has a complex place or an indefinite
real place only the centre and the preceding exceptional
case need be tested.

It remains to bound denominators without knowing \(D\).
Choose an integer \(M\ge1\) making
\[
       MB,\quad M(2B)^{-1},\quad Mx_0,\quad Mk
\]
integral in \(J_0\). At a place \(v\in D\) use the
maximum norm and the absolute value extending the usual
one on \(\Q_p\). If \(\|t\|_v>|M|_v^{-3}\), divide
\(t\) by a largest coordinate \(t_i\) to obtain \(y\)
of norm one. Then
\[
 |M q(y)|_v\le\|t\|_v^{-2}<|M|_v^6,\qquad
 \|2MB y\|_v\ge |M|_v^2 .
\]
The second bound follows by applying \(M(2B)^{-1}\).
Hensel's lemma in a coordinate of largest derivative
produces a zero of \(Mq\) congruent to \(y\) modulo the
maximal ideal, hence nonzero. This would give the infinite
orbit just excluded. Thus \(M^3x\) is integral at \(D\)
and also outside \(D\) by definition. Together with the
real bounds this gives a computable height bound independent
of \(J,D\). Use effective Northcott in \(K\), followed by
membership and equation tests, to finish the list.
\end{proof}

The proof bounds the heights in a finite zero set using
only the polynomial, uniformly in the subring, even before
assuming effective Northcott or decidable membership.
The split exception is necessary. For instance \(xy=1\)
has just two points in \(\Z^2\), neither at the centre.

\subsection{Why degree three cannot give this bounded projection}

\begin{proposition}\label{prop:projection123f}
Let \(K/\mathbb Q\) be totally real with effective Northcott
and let \(R\subseteq\mathcal O_K\) be a unital subring with
decidable membership. Consider a polynomial over
\(\mathbb Z\) of degree at most three in any positive
number of variables. Suppose some nonzero rational linear
form is bounded on its real zero set. Under the promise
of finitely many zeros over \(R\), one can list them all.
Neither the form nor a bound need be supplied.
\end{proposition}
\begin{proof}
Use Proposition~\ref{prop:lower122} for degree at most two
and ordinary root tests in one variable. For a cubic in
at least two variables, enumerate primitive integral linear
forms and positive integer bounds. Test each proposed
bound on the real zero set by real quantifier elimination.
The hypothesis guarantees termination. In fact one can
restrict the search for the form to a finite list.

Indeed, make a primitive form the first coordinate \(t\)
by an integral unimodular change and call the remaining
coordinates \(\mathbf y\). If the leading cubic restricted
to \(t=0\) were nonzero, choose a real vector \(\mathbf a\)
on which this restriction is nonzero. For every real \(t\)
the polynomial evaluated at \((t,x\mathbf a)\) would be
a cubic in \(x\), and so would have a real zero. This
contradicts boundedness. Thus the form divides the leading
cubic. Factorisation over \(\mathbb Q\) and a real
quantifier test for boundedness of each rational linear
factor can therefore also decide the projection hypothesis.

For every \(R\)-point, all conjugates of the first coordinate
are subject to the same real bound, since the coefficients
are rational and the coordinates are totally real. Integrality
bounds the finite contributions to height, so effective
Northcott gives a finite list of possible values of \(t\).
Test membership in \(R\). At each remaining value the
polynomial has degree at most two in \(\mathbf y\), by the
divisibility just proved. Each fibre has finitely many
\(R\)-points under the promise. Use
Proposition~\ref{prop:lower122} in each fibre and undo the
unimodular change.
\end{proof}

\section*{Acknowledgements}
The author thanks the contributors to the Goldbach Open Conjecture Platform
and the Zhihu AI4S Community. On a personal note, the author is grateful
to Sowon, Yerin, Eunha, Yuju, SinB and Umji of GFRIEND for eleven years
of companionship through their music.
\end{document}